\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{enumitem}\setlist{itemsep=1pt,topsep=3pt,leftmargin=1.6em}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\makeatletter
\@ifundefined{xmpquote}{}{}
\makeatother
\hypersetup{
  pdftitle={A 6-colouring of K\_36 with no monochromatic 4-cycle:
R\_6(C\_4) \textgreater= 37},
  pdfauthor={Daniel Kirtchakov},
  colorlinks=true,
  linkcolor={black},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={black},
  pdfcreator={LaTeX via pandoc}}

\title{A 6-colouring of \(K_{36}\) with no monochromatic 4-cycle:
\(R_6(C_4) \ge 37\)}
\author{Daniel Kirtchakov\\[3pt]
{\normalsize Independent researcher (\texttt{05oz}), no institutional affiliation}\\
{\normalsize daniel@halfounce.io, halfounce.io, ORCID \href{https://orcid.org/0009-0009-5213-4098}{0009-0009-5213-4098}}}
\date{Version 1.3, December 2026}

\begin{document}
\maketitle
\begin{abstract}
We give a colouring of the edges of the complete graph \(K_{36}\) with
six colours and no monochromatic 4-cycle. It shows \(R_6(C_4) \ge 37\);
with the upper bound printed in Radziszowski's survey, \(R_6(C_4)\) is
37 or 38. The colouring is a sum-colouring: \(\mathbb{Z}_{36}\) is
partitioned into six Sidon sets, and the edge \(\{x, y\}\) takes the
colour of the set that contains \(x + y\). The method is classical; what
is added, as far as the sources read show, is one partition, found by a
computer search, with a program that checks it and a Lean 4 check of the
lemma and of its instance. We also show that no colouring of \(K_{37}\)
with six colours and no monochromatic 4-cycle is obtained by adding one
vertex to a sum-colouring of \(K_{36}\) over an abelian group of order
36: by a proof for \(\mathbb{Z}_{36}\), and by computation for the other
three groups. A doctoral thesis that studies partitions of cyclic groups
into Sidon sets (L. M. Delgado Ordoñez, Universidad del Cauca, 2022),
read for this version, prints such partitions of \(\mathbb{Z}_{22}\) to
\(\mathbb{Z}_{31}\) for six classes, lists 32 as the least \(n\) for
which \(\mathbb{Z}_n\) has none, and does not treat \(\mathbb{Z}_{36}\).
\end{abstract}

\begin{quote}
\textbf{Computation, authorship and review.} The colouring, the programs
and this note, with section 8 and its proof, added in version 1.2, were
produced with Claude (Anthropic), directed by the author. How the
colouring was found plays no part in its validity: the statement is six
sets that can be checked by hand and a file that the program
\texttt{check\_k36.py} accepts. Lean 4 with Mathlib also checks the
lemma and its instance (\texttt{SidonPartition.lean}); section 8 is not
formalised in Lean. No human referee has read this note. On 2026-12-09 a
separate Claude Opus instance read the proof of section 8, in an earlier
wording, looking for errors, and found none. On 2026-12-10 another
Claude Opus instance, which wrote none of the files, checked version 1.2
with programs of its own: it found no error in the proof, the numbers or
the programs, and one wrong sentence in \texttt{README.md} and eleven
smaller points, all taken up before release. On 2026-12-10 Claude Mythos
5.2 also reviewed version 1.2, without running anything; its corrections
were made before release. Version 1.3 adds an abstract, sets the note as
an article and revises section 5, where the thesis {[}Del{]}, which
version 1.2 lists as not read, is now read; the theorem, the
proposition, the proofs, the programs and the data file are those of
version 1.2. On 2026-12-22 a separate Claude Fable 5.2 instance, which
wrote none of the files, checked version 1.3 against the thesis and
against version 1.2: it found no wrong statement about the thesis and no
change to a statement, proof, number, program or data file, and asked
for seven corrections of text and records and some smaller points, which
were taken up before release; the text changed after its check has not
been checked again by a separate party. \texttt{README.md} describes the
reviews and checks made before release, and with \texttt{LEAN-NOTES.md}
what is and is not formalised. Dates of the reading, checks and
computations named in this note are UTC.
\end{quote}

\textbf{Question.} Let \(R_k(C_4)\) be the least \(N\) such that every
colouring of the edges of the complete graph \(K_N\) with \(k\) colours
contains a 4-cycle whose four edges have one colour. Erdős Problem \#555
asks for the numbers \(R_k(C_{2n})\) {[}Blo{]}. For the 4-cycle and six
colours, the survey of Radziszowski prints \(34 \le R_6(C_4) \le 38\)
{[}Rad, p.~63{]}. This note gives a colouring of \(K_{36}\) which shows
\(R_6(C_4) \ge 37\). With the printed upper bound, \(R_6(C_4)\) is 37 or
38. Section 8, added in version 1.2, shows that a colouring of
\(K_{37}\) with six colours and no monochromatic 4-cycle cannot be made
by adding one vertex to a sum-colouring of \(K_{36}\) over an abelian
group of order 36, such as the colouring given here (by a proof for
\(\mathbb{Z}_{36}\); the other three abelian groups of order 36 have no
such sum-colouring, by computation).

\section{1. Result}\label{result}

\textbf{Theorem 1.} \(R_6(C_4) \ge 37\).

For comparison, {[}Rad, item 6.3.2(b){]} lists
\(R_k(C_4) \ge k^2 - k + 2\) when \(k - 1\) is a prime power, which is
32 for \(k = 6\), and \(R_k(C_4) \ge k^2 + 2\) when \(k\) is a prime
power. Six is the least \(k \ge 2\) that is not a prime power, and
\(37 = k^2 + 1\) for \(k = 6\). This note treats six colours only.

\section{2. The colouring}\label{the-colouring}

The vertices are the elements of \(\mathbb{Z}_{36}\). Let

\[\begin{aligned}
S_0 &= \{0, 4, 6, 9, 28, 29\}, & S_1 &= \{1, 10, 11, 13, 18, 33\}, & S_2 &= \{7, 8, 16, 20, 22, 27\},\\
S_3 &= \{2, 14, 21, 24, 25, 30\}, & S_4 &= \{12, 17, 19, 23, 31, 32\}, & S_5 &= \{3, 5, 15, 26, 34, 35\}.
\end{aligned}\]

The edge \(\{x, y\}\) gets colour \(i\) when \(x + y\) modulo 36 lies in
\(S_i\).

A subset \(S\) of an abelian group is a \emph{Sidon set} if
\(a + b = c + d\) with \(a, b, c, d \in S\) implies
\(\{a, b\} = \{c, d\}\); in \(\mathbb{Z}_n\) this says that the sums
\(a + b\) with \(a \le b\) are pairwise distinct. The six sets above
partition \(\mathbb{Z}_{36}\), and each is a Sidon set: each has 21 such
sums, pairwise distinct modulo 36 (step 6 of \texttt{check\_k36.py}).

\textbf{Lemma.} Let \(S_0, \dots, S_{k-1}\) be a partition of an abelian
group \(G\) into Sidon sets, and colour the edge \(\{x, y\}\) of the
complete graph on \(G\) by the index of the set that contains \(x + y\).
Then no 4-cycle has its four edges in one colour.

\emph{Proof.} Let \(x_1 x_2 x_3 x_4\) be a 4-cycle on four distinct
vertices whose sums \(a = x_1 + x_2\), \(b = x_2 + x_3\),
\(c = x_3 + x_4\), \(d = x_4 + x_1\) lie in one set \(S\). Then
\(a + c = b + d\), so \(\{a, c\} = \{b, d\}\) as multisets. If \(a = b\)
then \(x_1 = x_3\), and if \(a = d\) then \(x_2 = x_4\). Both contradict
the choice of four distinct vertices.~\(\square\)

By the lemma, the colouring above is a colouring of the 630 edges of
\(K_{36}\) with six colours and no monochromatic 4-cycle. This proves
Theorem 1.

\textbf{The method is classical.} Colouring \(\{i, j\}\) by \(i + j\) is
used by Chung and Graham {[}CG, proof of Theorem 3{]}: they work in
\(\mathbb{Z}_{k^2 - k + 1}\) with \(k - 1\) a prime power, and their
classes lie in the translates of a difference set modulo
\(k^2 - k + 1\), which are Sidon sets. Ling gives the lemma for any
abelian group {[}Lin, Theorem 3.1 and its proof{]}: if the group is
split into difference packings with parameter \(t\), the colouring of
\(\{x, y\}\) by the packing that contains \(x + y\) has no monochromatic
\(K_{2, t+1}\). With \(t = 1\) his difference packings are the Sidon
sets, the sets in which no nonzero element is a difference of two of
their elements in two ways (\(a + d = b + c\) is \(a - b = c - d\)), and
\(K_{2,2}\) is the 4-cycle. {[}Rad{]} cites Irving (1974) and Chung
(1974) for the same bound as {[}CG{]}; we have not read them, so we do
not say where the rule first appears. Partitions of cyclic groups into
Sidon sets are the subject of {[}DMRT{]}, and they give the lower bounds
for Sidon-Ramsey numbers of intervals in {[}EMRS{]}, which notes the
link with \(C_4\)-free graphs and with {[}CG{]}, and in {[}RRG{]}. What
this note adds to the construction, as far as the sources read show, is
one partition, of a group whose order is neither of the form
\(q^2 + q + 1\) or \(p(p - 1)\) with \(p\) prime nor the square of a
prime power, the orders of the partitions in {[}CG{]}, {[}RRG{]} and
{[}Lin{]}. It was found by a computer search.

\section{3. The check}\label{the-check}

The record holds the colouring as a \(36 \times 36\) matrix,
\texttt{K36\_6col.txt}, and a program, \texttt{check\_k36.py}, in
standard-library Python, run as \texttt{python3\ -I\ check\_k36.py}. The
SHA-256 of the matrix file is

\texttt{c08a0724e727d8b7376b5a7cf184a0d71d42741245d6071ce2611b59427a69d4}.

The program checks that the matrix is symmetric and equals the colouring
of section 2, and that the six sets partition \(\mathbb{Z}_{36}\) and
are Sidon sets. Without using the lemma, it checks by two methods that
no 4-cycle has one colour: in each colour any two vertices have at most
one common neighbour, and none of the \(3\binom{36}{4} = 176{,}715\)
four-cycles of \(K_{36}\) has its four edges in one colour. The six
colours have 104, 106, 104, 104, 106 and 106 edges. As a control, each
of the 3,150 colourings obtained by recolouring one edge is rejected by
the first method. The file was also checked by separately written
programs that are not part of the record. Lean 4 also checks the lemma
and the instance. No replay on a second machine has been made. A second
program, \texttt{check\_extension.py}, checks the computations of
section 8.

\section{4. What is claimed and what is
not}\label{what-is-claimed-and-what-is-not}

\begin{itemize}
\tightlist
\item
  \emph{Claimed:} the colouring, and with it the lower bound. It is a
  bound, not a value. Since version 1.2, also the proposition of section
  8.
\item
  \emph{The upper bound and the value.} ``37 or 38'' rests on the upper
  bound 38. {[}Rad{]} prints it with a citation to a preprint of L.
  Boza; we read arXiv:2409.12770 (v2, and the text of v1) and did not
  find the bound there. It also follows by counting from the value
  \(\mathrm{ex}(38; C_4) = 117\) listed in entry A006855 of the OEIS
  (oeis.org/A006855, read 2026-12-08):
  \(6 \cdot 117 = 702 < 703 = \binom{38}{2}\). We verified neither the
  survey's source nor that value. Deciding between 37 and 38 means
  deciding whether \(K_{37}\) has a colouring with six colours and no
  monochromatic 4-cycle. Section 8 excludes the colourings of \(K_{37}\)
  that are a sum-colouring over an abelian group of order 36 on some 36
  of their vertices. Nothing here decides the others, and counting does
  not decide it: the same entry lists \(\mathrm{ex}(37; C_4) = 113\),
  and \(6 \cdot 113 = 678 \ge 666 = \binom{37}{2}\).
\item
  \emph{The construction stops at 36.} A Sidon set with \(s\) elements
  in an abelian group of order \(n\) has \(s(s - 1)\) distinct nonzero
  differences, so \(s(s - 1) \le n - 1\). Hence six Sidon sets hold at
  most 36 elements when \(37 \le n \le 42\), and at most
  \(3 + 3\sqrt{4n - 3} < n\) elements when \(n \ge 43\): no abelian
  group of order above 36 is a union of six Sidon sets. For
  \(\mathbb{Z}_{37}\) this is what lies behind the entry 37 for six
  classes in Table 1 of {[}DMRT{]}, by its Proposition 2. For
  \(n \ge 9\) the Sidon property is also needed: if a class of a
  sum-colouring of \(\mathbb{Z}_n\) contains \(a, b, c, d\) with
  \(a + d = b + c\) and \(\{a, d\} \ne \{b, c\}\), then
  \(x,\ a - x,\ x - a + b,\ c - x\) is a 4-cycle in its colour for all
  but at most eight \(x\). So no sum-colouring of \(\mathbb{Z}_{37}\),
  the only group of order 37, has six colours and no monochromatic
  4-cycle.
\item
  \emph{No difficulty is claimed.} An exhaustive search over the Sidon
  sets of six elements in \(\mathbb{Z}_{36}\) finds such a partition
  within a second on a laptop. The search program is not part of the
  record. The program of section 8 counts all such partitions: there are
  9,072.
\end{itemize}

\section{5. Prior art, as of 2026-12-08 (UTC), with the additions of
\texorpdfstring{\mbox{2026-12-09}}{2026-12-09} and \texorpdfstring{\mbox{2026-12-22}}{2026-12-22} named
below}\label{prior-art-as-of-2026-12-08-utc-with-the-additions-of-2026-12-09-and-2026-12-22-named-below}

\textbf{Not found in the sources read.} None of the sources read states
a lower bound for \(R_6(C_4)\) above 34, a colouring of \(K_{34}\),
\(K_{35}\) or \(K_{36}\) with six colours and no monochromatic 4-cycle,
or a partition of \(\mathbb{Z}_{36}\) into six Sidon sets. The reading
and the searches were done by Claude models directed by the author;
dates, files and queries are in \texttt{SWEEP-RECORD.md}. Two sources
that version 1.1 lists as not read, {[}Lin{]} and {[}LM{]}, were read in
full on 2026-12-09, and neither of them states any of these either. The
thesis {[}Del{]}, which version 1.2 lists as not read, was read in full
on 2026-12-22; it states none of these either, and a paragraph below
says what it contains. Section 8 has its own paragraph on sources.

\emph{Read in full:} {[}DMRT{]}; {[}CG{]}; {[}EMRS{]}; {[}RRG{]};
{[}LL{]}, which has upper bounds only; arXiv:2309.08553, 2509.03784 and
2409.12770v2; {[}BuS{]}; the problem page {[}Blo{]} with its discussion
thread and its empty list of proof claims; the OEIS entry A006855;
section 6.3.2 of {[}Rad{]} with the reference entries it cites (the rest
of the survey was only searched); G. Exoo's page of Ramsey
constructions, the address {[}Rad{]} gives for the lower bound 34, which
has no cycle colouring; on 2026-12-09, {[}Lin{]} and {[}LM{]}; on
2026-12-22, {[}Del{]}.

On {[}DMRT{]}: with the same definition of Sidon set, its number is the
least \(n\) such that \(\mathbb{Z}_n\) has no partition into \(r\) Sidon
sets, and it notes (p.~269) that a lower bound \(m\) needs a partition
of \(\mathbb{Z}_n\) for every \(n \le m - 1\). It prints partitions for
three classes only, and the number 36 does not occur in it. Its abstract
says that the exact value is determined for five and six classes; the
paper prints none for them. Our reading, not a statement of {[}DMRT{]}:
for six classes that number is at most 32, because no Sidon set in
\(\mathbb{Z}_{32}\) has six elements (step 8 of \texttt{check\_k36.py};
Table 1 of {[}BS{]} has the same fact). The thesis {[}Del{]} prints the
value 32: see the next paragraph.

On {[}Del{]} (122 pages, in Spanish): its Chapter 5 studies the same
number for cyclic groups (its Definición 24), with a definition of Sidon
set equivalent to ours. It does not put the question in terms of graphs:
we found no edge-colouring and no 4-cycle in it. For six classes it
prints, for each \(n\) from 22 to 31, a partition of \(\mathbb{Z}_n\)
into six Sidon sets, found by exhaustive search (Ejemplo 22); a program
of ours, not part of the record, confirms that each of the ten is such a
partition. It takes the upper bound 32 from the non-existence of a
\((32, 6, 0, 1)\) almost difference set in \(\mathbb{Z}_{32}\), a
computer result of Zhang, Lei and Zhang that it cites (Ejemplo 21), and
its Tabla 5.5 lists the value 32 for six classes. It does not examine
\(\mathbb{Z}_{33}\), \(\mathbb{Z}_{34}\), \(\mathbb{Z}_{35}\) or
\(\mathbb{Z}_{36}\). There is no conflict with section 2. That number is
the least \(n\) for which \(\mathbb{Z}_n\) has no partition into six
Sidon sets, and the existence of such a partition is not monotone in
\(n\): \(\mathbb{Z}_{36}\) has one although \(\mathbb{Z}_{32}\) has
none. The thesis makes the same remark for its regular collections of
disjoint modular Golomb rulers, which have classes of equal size (p.~90:
the existence of one in \(\mathbb{Z}_m\) does not imply the existence of
one in \(\mathbb{Z}_{m'}\) for \(m' < m\)). The bound for \(R_6(C_4)\)
needs only one group that has such a partition, and by section 4 no
abelian group of order above 36 has one.

\emph{Read in part or searched:} {[}BS{]}; arXiv:1405.4535 (its body;
its appendix prints rulers with 10 to 13 marks only) and 2409.14409
(abstract, introduction, section 3), on disjoint Golomb rulers in
\(\{1, \dots, n\}\); arXiv:2411.14364v1 and 2402.16816; by keyword,
arXiv (eleven queries from 2026-10-01, three over all dates), DataCite
records and GitHub repositories.

\emph{Not read:} the colouring of \(K_{33}\) behind the printed 34, a
personal communication of 2015 that is not posted; T. Kløve, IEEE Trans.
Inform. Theory 36 (1990) 184-190, and J. B. Shearer, ibid. 44 (1998)
3151-3153, for which we found no open copy. By arXiv:1405.4535 these two
tabulate disjoint Golomb rulers in \(\{1, \dots, n\}\); six rulers with
six marks on \(\{1, \dots, 36\}\) are the interval form of our
partition, and the property modulo 36 is stronger. Also not read: Irving
1974, Chung 1974 and Lazebnik and Woldar 2000, which {[}Rad{]} cites for
the general bounds; Liang, Li, Xiu and Xu 2013 and Xu, Liang and Luo
2018 on Sidon-Ramsey numbers of intervals; Haanpää, Huima and Östergård
2004 on sets with distinct sums in \(\mathbb{Z}_n\); Gordon 2025 on
modular Golomb rulers. Not searched: Google Scholar, MathSciNet, zbMATH;
of lists of citing works, one was looked at. The searches were keyword
searches: a text that states the bound or prints the partition in other
words would be missed.

\section{6. What would falsify this}\label{what-would-falsify-this}

A 4-cycle with four edges of one colour in \texttt{K36\_6col.txt}, or a
file with the SHA-256 above that fails any of steps 2 to 6 of
\texttt{check\_k36.py}. For section 8: an extension by one vertex of a
sum-colouring of \(K_{36}\) over an abelian group of order 36 with six
colours and no monochromatic 4-cycle; an error in the proof; a Sidon set
of six elements of \(\mathbb{Z}_{36}\) with an admissible set of six
elements (against the proof) or of five (against the program); a
partition of \(\mathbb{Z}_2 \times \mathbb{Z}_{18}\),
\(\mathbb{Z}_3 \times \mathbb{Z}_{12}\) or
\(\mathbb{Z}_6 \times \mathbb{Z}_6\) into six Sidon sets. For priority,
not for truth: a source earlier than this note that states
\(R_6(C_4) \ge 37\) or prints a partition of \(\mathbb{Z}_{36}\) into
six Sidon sets, or a source earlier than version 1.2 that states the
proposition of section 8.

\section{7. Questions}\label{questions}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Is \(R_6(C_4)\) equal to 37 or to 38?
\item
  Does \(K_{36}\) have such a colouring that does not come from sums in
  an abelian group of order 36? Deleting a vertex from such a colouring
  of \(K_{37}\) leaves one of \(K_{36}\), and by section 8 that one is
  not a sum-colouring under any bijection of its vertices with an
  abelian group of order 36.
\end{enumerate}

\section{\texorpdfstring{8. Extending a sum-colouring of \(K_{36}\) by
one
vertex}{8. Extending a sum-colouring of K\_\{36\} by one vertex}}\label{extending-a-sum-colouring-of-k_36-by-one-vertex}

Added in version 1.2. A colouring of the edges of the complete graph on
an abelian group \(G\) is a \emph{sum-colouring} if the colour of
\(\{x, y\}\) depends only on \(x + y\). An \emph{extension} of a
colouring of the complete graph on a set \(V\) is a colouring, with the
same colours, of the edges from an added vertex \(w\) to all vertices of
\(V\), such that the complete graph on \(V \cup \{w\}\) has no
monochromatic 4-cycle.

\textbf{Proposition.} Let \(G\) be an abelian group of order 36. No
sum-colouring of the complete graph on \(G\) with six colours and no
monochromatic 4-cycle has an extension. (a) If \(G\) is not cyclic, the
complete graph on \(G\) has no such sum-colouring (by computation, step
8 of \texttt{check\_extension.py}). (b) If \(G = \mathbb{Z}_{36}\), such
sum-colourings exist and none has an extension: if some of the 36 edges
from an added vertex to such a colouring are coloured with the six
colours and no monochromatic 4-cycle arises, at most 5 of them have any
one colour, so at most 30 are coloured (proved below); by the
computation below, at most 4 and 24.

So in a colouring of \(K_{37}\) with six colours and no monochromatic
4-cycle, if there is one, deleting any vertex leaves a colouring of
\(K_{36}\) that is not a sum-colouring under any bijection of its 36
vertices with an abelian group of order 36.

\textbf{Reduction to six Sidon sets.} The abelian groups of order 36 are
\(\mathbb{Z}_{36}\), \(\mathbb{Z}_2 \times \mathbb{Z}_{18}\),
\(\mathbb{Z}_3 \times \mathbb{Z}_{12}\) and
\(\mathbb{Z}_6 \times \mathbb{Z}_6\). In each, the solutions of
\(2x = t\), if there are any, form a coset of the subgroup
\(\{x : 2x = 0\}\), which has 2, 4, 2 and 4 elements in these four
groups; step 1 of \texttt{check\_extension.py} counts the solutions for
every \(t\) and tests that there are at most 4. So every \(t \in G\) is
a sum \(x + y\) with \(x \ne y\), a sum-colouring gives a colour to
every element of \(G\), and its classes \(S_0, \dots, S_5\) partition
\(G\). Suppose that a class \(S\) contains \(a, b, c, d\) with
\(a + d = b + c\) and \(\{a, d\} \ne \{b, c\}\), so that \(a \ne b\) and
\(a \ne c\). For each \(x\), the vertices \(x\), \(a - x\),
\(x - a + b\), \(c - x\) have consecutive sums \(a\), \(b\), \(d\),
\(c\), all in \(S\), and they are distinct unless \(2x\) is one of
\(a\), \(c\), \(2a - b\), \(a + c - b\). At most \(4 \cdot 4 = 16\) of
the 36 elements \(x\) are excluded, and any other \(x\) gives a
monochromatic 4-cycle. So in a sum-colouring with no monochromatic
4-cycle every class is a Sidon set: this is the argument of section 4,
with the excluded \(x\) counted in each abelian group of order 36. A
Sidon set with \(s\) elements in a group of order 36 has
\(s(s - 1) \le 35\) distinct nonzero differences (section 4), so
\(s \le 6\), and six classes that cover 36 elements are six Sidon sets
of six elements each. Conversely, by the lemma of section 2, every
partition of \(G\) into Sidon sets gives a sum-colouring with no
monochromatic 4-cycle.

\textbf{The three groups other than \(\mathbb{Z}_{36}\).} In
\(\mathbb{Z}_2 \times \mathbb{Z}_{18}\) and in
\(\mathbb{Z}_3 \times \mathbb{Z}_{12}\) no set of six elements is a
Sidon set: none of the 324,632 six-element subsets that contain 0 is one
(step 8 of \texttt{check\_extension.py}), and a translate of a Sidon set
is a Sidon set. \(\mathbb{Z}_6 \times \mathbb{Z}_6\) has 1,728 Sidon
sets of six elements, and no six of them partition it: each meets the
four cosets of the subgroup \(2G = \{2x : x \in G\}\), which has order
9, in 3, 1, 1 and 1 elements (step 8), so six disjoint ones meet each
coset in an even number of elements, not in 9. An exhaustive search in
step 8 finds no such partition either. So these three groups have no
sum-colouring with six colours and no monochromatic 4-cycle, and the
proposition holds for them.

\textbf{Notation for \(\mathbb{Z}_{36}\).} From here on all arithmetic
is in \(\mathbb{Z}_{36}\), \(H = \{0, 6, 12, 18, 24, 30\}\) is its
subgroup of order 6, and \(H^* = \{6, 12, 18, 24, 30\}\) is the set of
its nonzero elements. Let \(S\) be a Sidon set of six elements. \(D(S)\)
is the set of differences \(s - t\) of distinct \(s, t \in S\), and
\(M(S)\) is the set of nonzero elements that are not in \(D(S)\).
\(G_S\) is the graph on \(\mathbb{Z}_{36}\) in which \(x\) and \(y\) are
joined when \(x \ne y\) and \(x + y \in S\); in the sum-colouring of a
partition into Sidon sets, the graph of the colour of \(S\) is \(G_S\).
A set \(N\) is \emph{admissible} for \(S\) if no two distinct elements
of \(N\) have a common neighbour in \(G_S\), that is, if there are no
three distinct \(a, b, z\) with \(a, b \in N\) and
\(a + z, b + z \in S\); \(\mathrm{cap}(S)\) is the largest size of an
admissible set.

If some of the edges from an added vertex \(w\) to \(\mathbb{Z}_{36}\)
are coloured and no monochromatic 4-cycle arises, then the set \(N_i\)
of vertices joined to \(w\) in colour \(i\) is admissible for \(S_i\):
two elements \(a, b\) of \(N_i\) with a common neighbour \(z\) in
\(G_{S_i}\) would close the 4-cycle \(w, a, z, b\) in colour \(i\).

\textbf{Fact 1.} \(D(S)\) has 30 elements, does not contain 18, and
\(D(S) = -D(S)\). So \(M(S) = \{18, a, -a, b, -b\}\) with
\(a, b \notin \{0, 18\}\) and \(a \ne \pm b\).

\emph{Proof.} If \(s - t = s' - t'\) with \(s \ne t\) and \(s' \ne t'\)
in \(S\), then \(s + t' = s' + t\), so \(\{s, t'\} = \{s', t\}\), and as
\(s \ne t\), \(s = s'\) and \(t = t'\): the 30 ordered pairs give 30
different differences. If \(s - t = 18\), then \(s + s = t + t\), so
\(s = t\). \(D(S) = -D(S)\) is clear. So \(M(S)\) has \(35 - 30 = 5\)
elements, contains 18 and is closed under negation; only 0 and 18 are
fixed by negation, so its other four elements form two pairs
\(\{a, -a\}\) and \(\{b, -b\}\).~\(\square\)

\textbf{Fact 2.} Let \(x \ne y\). If \(x - y \in M(S)\), no \(z\) has
\(x + z\) and \(y + z\) in \(S\); in particular \(x\) and \(y\) have no
common neighbour in \(G_S\). If \(x - y \in D(S)\), let \((s, t)\) be
the pair of elements of \(S\) with \(s - t = x - y\). Then
\(z = s - x = t - y\) is the only element with \(x + z\) and \(y + z\)
in \(S\). It is a common neighbour of \(x\) and \(y\) unless \(z = x\),
which happens exactly when \(2x = s\), and then \(x + y = t \in S\); or
\(z = y\), which happens exactly when \(2y = t\), and then
\(x + y = s \in S\).

\emph{Proof.} If \(x + z = s'\) and \(y + z = t'\) lie in \(S\), then
\(s' - t' = x - y\), so \(x - y \in D(S)\) and \((s', t') = (s, t)\) by
Fact 1.~\(\square\)

\textbf{Lemma 1.} Let \(N\) be admissible for \(S\), and call a pair
\(\{a, b\}\) of distinct elements of \(N\) \emph{exceptional} if
\(a - b \notin M(S)\). Then every exceptional pair is an edge of
\(G_S\), and no element of \(N\) lies in two exceptional pairs.

\emph{Proof.} Let \(\{a, b\}\) be exceptional. By Fact 2 exactly one
\(z\) has \(a + z\) and \(b + z\) in \(S\), and as \(N\) is admissible,
\(z = a\) or \(z = b\); in both cases \(a + b \in S\). If \(\{a, b\}\)
and \(\{a, b'\}\) are exceptional with \(b \ne b'\), then \(b\) and
\(b'\) lie in \(N\), both are neighbours of \(a\) in \(G_S\), and \(a\)
differs from both: the three elements \(b, b'\) and \(z = a\) contradict
admissibility.~\(\square\)

\textbf{Lemma 2.} No Sidon set \(S\) of six elements of
\(\mathbb{Z}_{36}\) has \(M(S) = H^* = \{6, 12, 18, 24, 30\}\).

\emph{Proof.} Suppose it has. Then \(D(S)\) is the set of the 30
elements outside \(H\). Let \(\chi(x) = i^x\), with \(i\) the imaginary
unit; it is well defined on \(\mathbb{Z}_{36}\) because 4 divides 36,
and \(\chi(6j) = (-1)^j\). As the sum of \(\chi\) over
\(\mathbb{Z}_{36}\) is 0,
\[\Bigl|\sum_{s \in S} \chi(s)\Bigr|^2 = \sum_{s, t \in S} \chi(s - t) = 6 + \sum_{d \notin H} \chi(d) = 6 - \sum_{h \in H} \chi(h) = 6 - (1 - 1 + 1 - 1 + 1 - 1) = 6.\]
But \(\sum_{s \in S} \chi(s) = u + iv\) with integers \(u, v\), and
\(u^2 + v^2 = 6\) has no integer solution.~\(\square\)

Lemma 2 is a case of known results, in other words. \(M(S) = H^*\) says
that the six elements of \(S\) lie in the six cosets of \(H\), one in
each, so \(S\) would be a \((36, 6)\)-resolvable modular Golomb ruler in
the terms of Buratti and Stinson {[}BuS, section 1{]}; by their Theorem
4.1 it would give a resolvable \((36, 6)\)-configuration, and by their
Theorem 4.7 there is none. With their Theorem 4.9 the same holds for a
subgroup of order 6 of any group of order 36. The proof above is a short
direct one for \(\mathbb{Z}_{36}\).

\textbf{Lemma 3.} Let \(M = \{18, a, -a, b, -b\}\) be a set of five
elements of \(\mathbb{Z}_{36}\) (so \(a, b \notin \{0, 18\}\) and
\(a \ne \pm b\)) other than \(H^*\). Call a set \(N\) \emph{\(M\)-near}
if its pairs of distinct elements with difference outside \(M\), its
\emph{exceptional} pairs, are pairwise disjoint. Then every \(M\)-near
set has at most five elements.

\emph{Proof.} A subset of an \(M\)-near set is \(M\)-near, so it is
enough to show that no \(M\)-near set \(N\) has six elements.

\emph{Step 1: \(N\) has an exceptional pair.} If not, then for every
\(x \in N\) the five nonzero elements of \(N - x\) lie in \(M\), so
\(N - x = M \cup \{0\} =: K\). Fix \(x_0 \in N\). For \(k \in K\),
\(x_0 + k\) lies in \(N\), so \(K = N - (x_0 + k) = K - k\). So
\(K - k = K\) for every \(k \in K\): \(K\) is a subgroup of order 6,
\(K = H\), and \(M = H^*\), which is excluded.

\emph{Step 2: reduction.} Let \(\{x, y\}\) be an exceptional pair.
\(M\)-nearness depends on differences only, so we may replace \(N\) by
\(N - x\) and \(y\) by \(y - x\). Now \(0\) and \(y\) lie in \(N\),
\(y \notin M \cup \{0\}\), and the other four elements of \(N\) form a
set \(P \subseteq M\), because their pairs with 0 are not exceptional (0
already lies in the exceptional pair \(\{0, y\}\)). The exceptional
pairs inside \(P\) are pairwise disjoint.

\emph{Step 3: the case \(18 \in P\).} At most one element of \(P\) forms
an exceptional pair with 18, so at least two elements \(p \ne 18\) of
\(P\) have \(p - 18 = p + 18 \in M\). For \(p \in \{a, -a, b, -b\}\),
\(p + 18\) is neither \(p\) nor 18. So \(p + 18 \in M\) means
\(p + 18 = -p\), that is \(p \in \{9, 27\}\), or \(p + 18\) is one of
the two elements of \(M\) outside \(\{18, p, -p\}\).

\begin{itemize}
\tightlist
\item
  If \(9 \in M\), then \(M = \{18, 9, 27, c, -c\}\) with
  \(c \notin \{0, 9, 18, 27\}\). The elements \(p \ne 18\) of \(M\) with
  \(p + 18 \in M\) are exactly 9 and 27: for \(p = \pm c\), \(p + 18\)
  would be 9, 27 or \(-p\), which gives \(p = 27\), \(p = 9\) or
  \(2p = 18\), all excluded. So \(P\) contains 9 and 27, and its fourth
  element \(p_0 \in \{c, -c\}\) forms the exceptional pair with 18. Then
  \(p_0\) lies in no other exceptional pair, so \(p_0 - 9 \in M\). But
  \(p_0 - 9 = 18\), \(9\), \(27\) give \(p_0 = 27\), \(18\), \(0\);
  \(p_0 - 9 = p_0\) is absurd; and \(p_0 - 9 = -p_0\) gives
  \(2p_0 = 9\), impossible because 9 is odd. Contradiction.
\item
  If \(9 \notin M\), some \(p \in P\) has \(p + 18 \in M\) outside
  \(\{18, p, -p\}\). Exchanging the names \(a\) and \(-a\), or \(a\) and
  \(b\), or \(b\) and \(-b\), does not change \(M\), so we may call this
  element \(a\) and then \(a + 18 = b\); so
  \(M = \{18, a, a + 18, -a, -a + 18\}\), five distinct elements because
  \(a \notin \{0, 9, 18, 27\}\). Among the four elements other than 18,
  the pairs \(\{a, a + 18\}\) and \(\{-a, -a + 18\}\) have difference
  18; \(\{a, -a\}\) and \(\{a + 18, -a + 18\}\) have difference
  \(\pm 2a\); \(\{a, -a + 18\}\) and \(\{a + 18, -a\}\) have difference
  \(\pm(2a + 18)\). Now \(2a \notin M\): \(2a = 18\) gives
  \(a \in \{9, 27\}\); \(2a = a\) and \(2a = a + 18\) give
  \(a \in \{0, 18\}\); \(2a = -a\) gives \(3a = 0\),
  \(a \in \{12, 24\}\); \(2a = -a + 18\) gives \(3a = 18\),
  \(a \in \{6, 30\}\); and \(a \in \{6, 12, 24, 30\}\) makes
  \(M = H^*\). In the same way \(2a + 18 \notin M\):
  \(2a + 18 \in \{18, a, a + 18\}\) gives \(a \in \{0, 18\}\), and
  \(2a + 18 = -a\) or \(2a + 18 = -a + 18\) give \(3a = 18\) or
  \(3a = 0\), so again \(a \in \{0, 18\}\) or \(M = H^*\). (\(M\) is
  closed under negation, so the signs do not matter.) So among these
  four elements only the pairs \(\{a, a + 18\}\) and \(\{-a, -a + 18\}\)
  have their difference in \(M\). \(P\) contains three of the four; any
  three of them contain both elements of one of those two pairs and one
  element \(u\) of the other, and \(u\) forms an exceptional pair with
  both. Two exceptional pairs share \(u\). Contradiction.
\end{itemize}

\emph{Step 4: the case \(18 \notin P\).} Then \(P = \{a, -a, b, -b\}\).
Its six pairs have the differences \(\pm 2a\) for \(\{a, -a\}\),
\(\pm 2b\) for \(\{b, -b\}\), \(\pm(a - b)\) for \(\{a, b\}\) and
\(\{-a, -b\}\), and \(\pm(a + b)\) for \(\{a, -b\}\) and \(\{-a, b\}\).
The exceptional pairs are disjoint. If \(a - b \notin M\), the two
disjoint pairs \(\{a, b\}\) and \(\{-a, -b\}\) are exceptional and cover
\(P\), so no other pair is: \(2a\), \(2b\) and \(a + b\) lie in \(M\).
If \(a + b \notin M\), in the same way \(2a\), \(2b\) and \(a - b\) lie
in \(M\). So one of three statements holds: (\(\alpha\)) \(a - b\) and
\(a + b\) lie in \(M\); (\(\beta\)) \(2a\), \(2b\) and \(a + b\) lie in
\(M\); (\(\gamma\)) \(2a\), \(2b\) and \(a - b\) lie in \(M\).
(\(\gamma\)) is (\(\beta\)) with \(b\) replaced by \(-b\), which does
not change \(M\), so it is enough to refute (\(\alpha\)) and
(\(\beta\)).

(\(\alpha\)) \(a - b \in M\) is neither \(a\) (as \(b \ne 0\)) nor
\(-b\) (as \(a \ne 0\)), so \(a - b = 18\), or \(a - b = -a\)
(\(b = 2a\)), or \(a - b = b\) (\(a = 2b\)). Likewise \(a + b\) is
neither \(a\) nor \(b\), so \(a + b = 18\), or \(b = -2a\), or
\(a = -2b\). The nine combinations:

\begin{itemize}
\tightlist
\item
  \(a - b = 18\) and \(a + b = 18\): \(2b = 0\), \(b \in \{0, 18\}\),
  excluded.
\item
  \(a - b = 18\) and \(b = -2a\): \(3a = 18\), \(a \in \{6, 30\}\),
  \(b = a - 18\): \(M = H^*\).
\item
  \(a - b = 18\) and \(a = -2b\): \(3b = 18\), \(b \in \{6, 30\}\),
  \(a = b + 18\): \(M = H^*\).
\item
  \(b = 2a\) and \(a + b = 18\): \(3a = 18\), \(a \in \{6, 30\}\),
  \(b \in \{12, 24\}\): \(M = H^*\).
\item
  \(b = 2a\) and \(b = -2a\): \(4a = 0\), \(a \in \{9, 27\}\),
  \(b = 18\), excluded.
\item
  \(b = 2a\) and \(a = -2b\): \(5a = 0\), \(a = 0\), excluded.
\item
  \(a = 2b\) and \(a + b = 18\): \(3b = 18\), \(b \in \{6, 30\}\),
  \(a \in \{12, 24\}\): \(M = H^*\).
\item
  \(a = 2b\) and \(b = -2a\): \(5b = 0\), \(b = 0\), excluded.
\item
  \(a = 2b\) and \(a = -2b\): \(4b = 0\), \(b \in \{9, 27\}\),
  \(a = 18\), excluded.
\end{itemize}

(The solution 18 of \(3a = 18\) and the solutions 0 and 18 of \(4a = 0\)
are left out, because \(a, b \notin \{0, 18\}\).)

(\(\beta\)) \(2a \in M\) and \(2a \ne a\), so \(2a = 18\)
(\(a \in \{9, 27\}\)), or \(2a = -a\) (\(a \in \{12, 24\}\)), or
\(2a = \pm b\). Likewise \(b \in \{9, 27\}\), or \(b \in \{12, 24\}\),
or \(2b = \pm a\). And \(a + b \in M\) means \(a + b = 18\), or
\(b = -2a\), or \(a = -2b\), as in (\(\alpha\)). The combinations of the
first two conditions, each also with \(a\) and \(b\) exchanged:

\begin{itemize}
\tightlist
\item
  \(a, b \in \{9, 27\}\): then \(b = \pm a\), excluded.
\item
  \(a \in \{9, 27\}\) and \(b \in \{12, 24\}\): \(a + b\) is odd, so it
  is not 18; \(-2a = 18\) is not \(b\); \(-2b\) is even, so it is not
  \(a\). So \(a + b \notin M\).
\item
  \(a \in \{9, 27\}\) and \(2b = \pm a\): impossible, as \(a\) is odd.
\item
  \(a, b \in \{12, 24\}\): then \(b = \pm a\), excluded.
\item
  \(a \in \{12, 24\}\) and \(2b = \pm a\): \(b \in \{6, 12, 24, 30\}\);
  \(b \in \{12, 24\}\) means \(b = \pm a\), and \(b \in \{6, 30\}\)
  gives \(M = H^*\).
\item
  \(2a = \pm b\) and \(2b = \pm a\): \(4a = \pm a\), so \(3a = 0\) or
  \(5a = 0\); \(a \in \{12, 24\}\) gives \(b = \pm 2a \in \{12, 24\}\),
  that is \(b = \pm a\), and \(a = 0\) is excluded.
\end{itemize}

Every combination is excluded. This proves Lemma 3.~\(\square\)

\textbf{Theorem 2.} \(\mathrm{cap}(S) \le 5\) for every Sidon set \(S\)
of six elements of \(\mathbb{Z}_{36}\).

\emph{Proof.} Let \(N\) be admissible for \(S\), and let \(M = M(S)\),
of the form of Fact 1, and other than \(H^*\) by Lemma 2. By Lemma 1 the
pairs of elements of \(N\) with difference outside \(M\) are pairwise
disjoint: \(N\) is \(M\)-near. By Lemma 3, \(N\) has at most five
elements.~\(\square\)

\textbf{Corollary.} Let \(S_0, \dots, S_5\) be a partition of
\(\mathbb{Z}_{36}\) into Sidon sets. If some of the 36 edges from an
added vertex are coloured with the six colours and no monochromatic
4-cycle arises, each colour is used at most 5 times, so at most 30 edges
are coloured. In particular the sum-colouring of the partition has no
extension.

\emph{Proof.} Whether all or only some of the edges at the added vertex
are coloured, each set \(N_i\) is admissible for \(S_i\), which has six
elements (see the reduction), so \(N_i\) has at most 5 elements; an
extension would colour all 36 edges.~\(\square\)

With the reduction, the corollary proves the proposition for
\(\mathbb{Z}_{36}\).

\textbf{The computation.} The program \texttt{check\_extension.py} is
written in standard-library Python and run as
\texttt{python3\ -I\ check\_extension.py}. It reads no file. It checks
from the definitions: that \(\mathbb{Z}_{36}\) has 1,728 Sidon sets of
six elements, among all 1,947,792 six-element subsets (step 2); Fact 1,
Fact 2 except its last sentence, and Lemma 2 for each of them (steps 3
and 4); that \(\mathrm{cap}(S) = 4\) for each, by listing every
admissible set, and Lemma 1 on every admissible set (step 5); Lemma 3
with 4 in place of 5: the largest \(M\)-near set has 4 elements for 135
of the 136 sets \(M = \{18, a, -a, b, -b\}\), and 6 for
\(\{6, 12, 18, 24, 30\}\) (step 6); that \(\mathbb{Z}_{36}\) has 9,072
partitions into six Sidon sets, and that a search for extensions that
does not use \(\mathrm{cap}\) finds none for the colouring of section 2
(step 7); and the facts on the other three groups used above (step 8).
Its controls run the same routines where the answer is known (step 9).
Deleting any one vertex from the colouring of section 2, the search
finds the colours of the edges at that vertex as the only extension of
the rest. It finds extensions of sum-colourings over \(\mathbb{Z}_4\),
\(\mathbb{Z}_3 \times \mathbb{Z}_3\),
\(\mathbb{Z}_4 \times \mathbb{Z}_4\) and
\(\mathbb{Z}_5 \times \mathbb{Z}_5\), none over \(\mathbb{Z}_9\) and
\(\mathbb{Z}_{16}\), and, with 2, 3 and 4 colours, no second extension,
as \(R_2(C_4) = 6\), \(R_3(C_4) = 11\) and \(R_4(C_4) = 18\) {[}Rad{]}
require. On a laptop it ran in less than a minute. The following rest on
this program and have no proof in the text: the bound 4 (the proof gives
5); that \(\mathbb{Z}_2 \times \mathbb{Z}_{18}\) and
\(\mathbb{Z}_3 \times \mathbb{Z}_{12}\) have no Sidon set of six
elements; the pattern 3, 1, 1, 1 in
\(\mathbb{Z}_6 \times \mathbb{Z}_6\); and the count 9,072. So the
proposition is proved in the text for \(\mathbb{Z}_{36}\) and rests on
the program for the other three groups. Nothing in this section is
formalised in Lean.

\textbf{What the argument uses and where it stops.} It uses
\(\mathbb{Z}_{36}\) in three places: 18 is the only element of order 2
(Fact 1), the character of order 4 (Lemma 2), and the arithmetic of
Lemma 3. It says nothing about colourings of \(K_{37}\) that are not a
sum-colouring over an abelian group of order 36 on any 36 of their
vertices. For a prime power \(k\) some sum-colourings of \(K_{k^2}\) do
extend, by sources cited here and not checked. If \(D\) is a relative
difference set with parameters \((k, k, k, 1)\) in an abelian group of
order \(k^2\), with forbidden subgroup \(N\), its translates by the
elements of \(N\) partition the group into \(k\) Sidon sets {[}Lin,
proof of Corollary 3.3{]}, and \(M(D) \cup \{0\} = N\); the proof of
{[}Lin, Theorem 3.4{]} extends their sum-colouring by one vertex, joined
in each colour to the \(k\) elements of one coset of \(N\). Not every
partition of such a group into \(k\) Sidon sets gives a sum-colouring
that extends: step 9 of \texttt{check\_extension.py} finds an extension
for none of the 54 partitions of \(\mathbb{Z}_9\) and none of the 384 of
\(\mathbb{Z}_{16}\), and for only 24 of the 168 partitions of
\(\mathbb{Z}_3 \times \mathbb{Z}_3\). {[}Lin{]} says that Lazebnik and
Woldar (J. Combin. Theory Ser. B 79 (2000) 172-176, not read) first
proved this bound for odd prime powers, and {[}LM{]} proves it for every
prime power, also by adding one vertex to a colouring of \(K_{k^2}\).
Lemma 2 says that no Sidon set of six elements of \(\mathbb{Z}_{36}\)
has \(M(S) \cup \{0\}\) a subgroup, and Step 1 of Lemma 3 says that six
elements with all their pairwise differences in \(M(S)\) would need one.

\textbf{Sources.} We did not find the proposition, or its case
\(\mathbb{Z}_{36}\), in the sources read for it, as of 2026-12-09 (UTC):
section 6.3.2 of {[}Rad{]}; {[}Lin{]}; {[}LM{]}; {[}Yu{]}, whose theorem
is of the same kind for longer cycles (the colouring of \(K_{q^2}\) by
the parallel classes of an affine plane of order \(q = 2n - 1\),
\(n \ge 3\), extends by \(n - 1\) vertices, and not by more, without a
monochromatic \(C_{2n}\)); papers and records of 2024 to 2026 on
multicolour Ramsey numbers involving \(C_4\), some read only in part;
pages that list attempts on Erdős Problem \#555; and keyword searches of
arXiv, Zenodo, GitHub and the web. \texttt{SWEEP-RECORD.md}, section 6,
lists them with what each contains. Not read: Lazebnik and Woldar 2000,
Irving 1974, Chung 1974. A text that states the proposition in other
words would be missed by the searches. A computation we made in October
2026 reached the same verdict: the SAT solver CaDiCaL, with its LRAT
proofs replayed by a proof checker, on one representative of each of the
55 orbits of the 9,072 partitions under the maps \(x \mapsto ux + 2t\)
with \(u\) a unit (the map \(x \mapsto ux + t\) carries the
sum-colouring of a partition \(P\) to that of \(uP + 2t\)), and a solver
run without proofs on all 9,072 partitions. It was not published and is
not part of this record.

\section{References}\label{references}

\begin{itemize}[label={},leftmargin=1.6em,itemindent=-1.6em]
\tightlist
\item
  {[}Blo{]} T. F. Bloom, Erdős Problem \#555,
  https://www.erdosproblems.com/555, accessed 2026-12-08.
\item
  {[}BS{]} M. Buratti and D. R. Stinson, New results on modular Golomb
  rulers, optical orthogonal codes and related structures, Ars Math.
  Contemp. 20 (2021) 1-27, arXiv:2007.01908v2.
\item
  {[}BuS{]} M. Buratti and D. R. Stinson, On resolvable Golomb rulers,
  symmetric configurations and progressive dinner parties, J. Algebraic
  Combin. 55 (2022) 141-156, arXiv:2004.04088v2.
\item
  {[}CG{]} F. R. K. Chung and R. L. Graham, On multicolor Ramsey numbers
  for complete bipartite graphs, J. Combin. Theory Ser. B 18 (1975)
  164-169.
\item
  {[}Del{]} L. M. Delgado Ordoñez, Reglas Golomb generalizadas y la
  teoría de Ramsey, doctoral thesis (director C. A. Trujillo Solarte),
  Universidad del Cauca, Popayán, title page dated December 2022,
  https://repositorio.unicauca.edu.co/xmlui/handle/123456789/6872, read
  2026-12-22. {[}DMRT{]} acknowledges a project of the same title. The
  thesis says that its Chapter 5 is part of a preprint by the four
  authors of {[}DMRT{]}.
\item
  {[}DMRT{]} L.-M. Delgado, A. Montejano, H. Ruiz and C. Trujillo, Sidon
  sets and Sidon-partitions in cyclic groups through almost different
  sets, Procedia Computer Science 223 (2023) 267-274,
  doi:10.1016/j.procs.2023.08.237.
\item
  {[}EMRS{]} M. A. Espinosa-García, A. Montejano, E. Roldán-Pensado, J.
  D. Suárez, Sidon-Ramsey and \(B_h\)-Ramsey numbers,
  arXiv:2111.08076v2.
\item
  {[}Lin{]} A. C. H. Ling, Some applications of combinatorial designs to
  extremal graph theory, Ars Combin. 67 (2003) 221-229.
\item
  {[}LL{]} T.-Y. Li and Q.-Z. Lin, Upper bounds on the multicolor Ramsey
  numbers \(r_k(C_4)\), Acta Math. Appl. Sin. Engl. Ser. 41(1) (2025)
  286-294.
\item
  {[}LM{]} F. Lazebnik and D. Mubayi, New lower bounds for Ramsey
  numbers of graphs and hypergraphs, Adv. Appl. Math. 28 (2002) 544-559.
\item
  {[}Rad{]} S. P. Radziszowski, Small Ramsey Numbers, Electron. J.
  Combin., Dynamic Survey DS1, revision 18 (24 April 2026).
\item
  {[}RRG{]} E. Roldán-Pensado, M. Raggi, T. Garibay, Bounds for
  Sidon-Ramsey and van der Waerden numbers, arXiv:2611.41715v1.
\item
  {[}Yu{]} Y. Yu, Erdős Problem 555: A Sharp Extension Threshold for the
  Affine-Plane Colouring, Zenodo, 1 December 2026,
  doi:10.5281/zenodo.24701755.
\end{itemize}

\end{document}